\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{hyperref}
\usepackage{verbatim}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\W}{\mathsf W}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\mw}{\mathrm{mw}}
\title{The W tensor costs the mean width\\ at Euclidean spectral points in the plane,\\ over every field}
\author{David Niedbala Giraudin\\[2pt]\small Independent researcher, France\\ \small ORCID 0009-0009-1526-1178}
\date{January 3, 2027}
\begin{document}
\maketitle

\begin{abstract}
In the Euclidean price systems on the asymptotic spectrum of tensors recently
constructed by OpenAI, a bit shared by finitely many sites costs the mean width
of their convex hull. For the W tensor, and more generally for the fixed-degree
tensors of size a power of the characteristic $p>0$, a lemma of OpenAI gives the
same price in every dimension; for the W tensor this covers characteristic $2$
only. We show that over \emph{every} field the W tensor placed on a finite set of
sites in a plane costs the mean width: on a triangle it costs half the perimeter,
so the corresponding spectral point takes the value $2$ on $\W$, its asymptotic
rank. The proof rests on an inequality valid for every spectral point over every
field, $F(\W_A)\,F(\W_B)\ge F(\W_{A\cup B})\,F(E_{pq})$ whenever
$p,q\in A\cap B$, where $E_{pq}$ is the binary wire. In characteristic different
from $2$ and dimension at least three we only bound the price: on a regular
tetrahedron of edge $1$ it lies between $1+1/\sqrt2$ and the mean width
$1.8245\ldots$ The results are conditional on the statements of the OpenAI
preprints which we use; they are listed explicitly.
\end{abstract}

\section{Setting and results}

\subsection{Spectral points, prices, and the inputs we use}
We use the framework of \cite{OAI}. Fix a field $k$ and a finite set $J$ of
parties. A \emph{spectral point} $F$ \cite{Str88} assigns a nonnegative real to every
tensor on $J$; it is monotone under restriction (local linear maps),
multiplicative under $\otimes$, additive under $\oplus$, and $F(\Delta_J(r))=r$.
For $S\subseteq J$, $\Delta_S(r)$ is the diagonal tensor sharing an $r$-valued label
among the parties of $S$ (trivial elsewhere) and $E_{ab}(r)=\Delta_{\{a,b\}}(r)$ is
a wire. Write $H=\log_2F$ (the \emph{price}), $\delta(S)=H(\Delta_S(2))$ and
$d(a,b)=H(E_{ab}(2))$; then $H(\Delta_S(r))=\delta(S)\log_2r$.
A \emph{spectral space} is a metric space with prices $H(T;x)$ for all finite
placements $x$ of tensors, given on each finite set of positive diameter by a
spectral point up to the scale $\delta$, with wires priced by the distance.

We use the following statements of \cite{OAI}, with their numbering.
\begin{itemize}
\item[(I1)] \emph{Closure} (Lemmas 2.1 and 2.3):
a price bound valid on a set of tensors at a fixed placement holds on its Zariski
closure; spectral values of tensors defined over $k$ are the same over an
extension of $k$. In particular prices do not increase under degeneration.
\item[(I2)] \emph{Copying} (Proposition 5.2): in a spectral space, if $T$ carries the
same $r$-valued basis label at each site of a finite nonempty set $I$, and $T'$ is
obtained by appending a copy of this label at a site $z\notin I$, then
$H(T')\le H(T)+\bigl(\delta(I\cup\{z\})-\delta(I)\bigr)\log_2r$.
\item[(I3)] \emph{Flats} (Proposition 3.3, Lemma 5.1, Theorem 5.3): a spectral flat
(a Euclidean space with spectral prices whose wires cost their length) carries
prices that are jointly convex in the leg positions, translation invariant and
positively homogeneous; on it $\delta(S)=\mw(S)$, the mean width of $\conv S$
normalized so that a segment has its length as mean width. Such flats exist in
every dimension over every field (Theorem 1.2), and on a Hilbert space the prices
can moreover be taken invariant under isometries (Theorem 6.1).
\item[(I4)] \emph{Characteristic $p$} (\cite[Lemma 8.1]{Sun}, with the inequality
(8.3) of its proof): over an algebraically closed field of characteristic $p>0$,
for the compatible Euclidean prices, the fixed-degree tensor of size a power $m$
of $p$ on a finite set $C$ of sites has the price of a common label of size $m$,
that is, $(\log_2m)\,\mw(C)$, in every dimension. For $p=m=2$ this tensor is the W
tensor. We use (I4) only in the last assertion of Proposition~\ref{prop:far}.
\end{itemize}
In the plane $\mw(S)$ is half the perimeter of $\conv S$, a segment being counted
twice. Throughout, a \emph{flat} means a spectral flat with the prices of
\cite[Lemma 5.1]{OAI}; they include the isometry-invariant system on a Hilbert
space.

\subsection{The W tensor}
For a finite set $X$ of at least two sites let
\[
 \W_X=\sum_{x\in X} e_1^{(x)}\otimes\bigotimes_{y\ne x}e_0^{(y)}\ \in\ \bigotimes_{x\in X}k^2 ,
\]
and write $\omega(X)=H(\W_X)$ for its price ($\omega$ of a singleton is $0$).
Thus $\W_{\{a,b\}}$ is the wire $E_{ab}(2)$ up to a change of basis and $\W_X$
on three sites is the usual W tensor. Let $\cA=k[\sigma]/(\sigma^2)$ and
$\int_\sigma\colon\cA\to k$ the coefficient of $\sigma$. Identifying a vector
$(x_0,x_1)\in k^2$ at a site with $x_0+x_1\sigma$,
\begin{equation}\label{eq:frob}
 \W_X\bigl((a_x)_{x\in X}\bigr)=\int_\sigma\prod_{x\in X}a_x(\sigma),
\end{equation}
as a multilinear form.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $F$ be a spectral point on a finite set $J$ over any field, let
$A,B\subseteq J$ and let $p\ne q$ be two elements of $A\cap B$. Then
\[
 F(\W_A)\,F(\W_B)\ \ge\ F(\W_{A\cup B})\,F(E_{pq}(2)).
\]
Equivalently, in every spectral space,
$\omega(A)+\omega(B)\ge\omega(A\cup B)+d(p,q)$.
\end{theorem}

\begin{theorem}\label{thm:triangle}
On a flat over any field, the W tensor on the vertices of any triangle costs half
its perimeter. Equivalently the normalized spectral point $F_S$ of the three sites
satisfies $F_S(\W)=2$.
\end{theorem}

\begin{theorem}\label{thm:planar}
On a flat over any field, for every finite set $X$ contained in a plane,
$\omega(X)=\mw(X)$, half the perimeter of $\conv X$. Thus $\W_X$ and the shared
bit $\Delta_X(2)$ have the same price.
\end{theorem}

\begin{proposition}\label{prop:far}
On a flat over any field, let $X$ be a finite set, let $a,b,p,q\in\conv X$ with $p\ne q$, and
let $z$ be any point. Then
\[
 \omega(X)\ \ge\ \tfrac12\bigl(|z-a|+|z-b|+|a-b|\bigr)
 -\tfrac12\bigl(|z-p|+|z-q|-|p-q|\bigr).
\]
For the vertex set of a regular tetrahedron of edge $1$,
\[
 1+\tfrac1{\sqrt2}\ \le\ \omega(X)\ \le\ \mw(X)=\tfrac3\pi\bigl(\pi-\arccos\tfrac13\bigr)=1.8245\ldots,
\]
with equality on the right in characteristic $2$ for the prices of (I4).
\end{proposition}

The W tensor has asymptotic subrank $2^{h(1/3)}\approx1.89$ and asymptotic
rank $2$ \cite{Str91}, so every spectral point takes on it a value between these
two numbers; Theorem~\ref{thm:triangle} says that the Euclidean points attain the
largest one.

\begin{remark}[Two spectral points with the same wires and shared labels]\label{rem:two}
Let $k=\mathbb C$ and let $S=\{a,b,c\}$ be the vertices of a nondegenerate
triangle of a flat, with half-perimeter $h$. Put
$\theta_a=(|a-b|+|a-c|-|b-c|)/2h$ and similarly $\theta_b,\theta_c$; these are
positive and sum to $1$. The quantum functional $F^\theta$ of \cite{CVZ} is a
spectral point on $S$; since the marginals of a wire and of the shared bit are
maximally mixed, $\log_2F^\theta(E_{xy}(r))=(\theta_x+\theta_y)\log_2r=(|x-y|/h)\log_2r$
and $F^\theta(\Delta_S(r))=r$. Thus $F^\theta$ and the normalized Euclidean point
$F_S$ take the same values on all wires and all shared labels on $S$. They differ
on $\W$: for every tensor, $F^\theta$ is at most Strassen's upper support
functional \cite{CVZ}, which for $\W$ in the standard basis is at most
$2^{\max_P\sum_x\theta_xh(P_x)}$, the maximum being over probability vectors
$P=(P_a,P_b,P_c)$ on the three terms of $\W$ and $h$ the binary entropy. The
exponent equals $1$ only if $P_a=P_b=P_c=\frac12$, which is impossible, so
$F^\theta(\W)<2=F_S(\W)$ by Theorem~\ref{thm:triangle}. Hence, conditionally on
(I1)--(I3), the prices of wires and shared labels on three sites do not determine
the price of $\W$.
\end{remark}

\begin{question}\label{q:odd}
Over a field of characteristic different from $2$, does $\omega(X)=\mw(X)$ hold
for finite subsets of flats of dimension at least three? By (I4) it does in
characteristic $2$ for the compatible Euclidean prices; a negative answer would give Euclidean prices that depend on
the characteristic.
\end{question}

\paragraph{Status and attribution.} In characteristic $2$,
Theorems~\ref{thm:triangle} and \ref{thm:planar} are contained, for the
compatible Euclidean prices, in (I4), which is due to OpenAI \cite{Sun} and holds
there in every dimension. What this note adds
is Theorem~\ref{thm:main}, over every field, and its consequences in
characteristic different from $2$: Theorems~\ref{thm:triangle} and
\ref{thm:planar}, the bounds of Proposition~\ref{prop:far} and Remark~\ref{rem:two}. These are
\textsc{proved}, conditionally on (I1)--(I3). The proof of Theorem~\ref{thm:main}
combines the two-block decomposition of Proposition~\ref{prop:blocks} with the
shared-leg separation inequality (Lemma~\ref{lem:blocks}), which is not ours: it
is due to \cite{Zhou}, and we also give a derivation of it from (I1)--(I2). The algebraic identities of
Proposition~\ref{prop:blocks} are in addition \textsc{verified} by the exact
integer computation of Section~\ref{sec:script}. Question~\ref{q:odd} is
\textsc{open}. Nothing in this note has been checked by a third party, and we
have not found Theorem~\ref{thm:main}, nor the planar price in characteristic
different from $2$, in the literature.

\section{Two common sites, over every field}

Let $\cB=k[\sigma,\tau]/(\sigma^2,\tau^2)$ with $\int_{\sigma\tau}$ the
coefficient of $\sigma\tau$, and put
\[
 \delta=\sigma+\tau,\qquad \varepsilon=\sigma-\tau,\qquad\text{so that}\qquad
 \varepsilon\,\delta=\sigma^2-\tau^2=0 .
\]

\begin{proposition}[Two blocks]\label{prop:blocks}
Let $p\ne q$ in $A\cap B$. Then $\W_A\otimes\W_B$ degenerates to a tensor
\[
 Y\;=\;X_1\otimes e_1^{(p)}\otimes e_1^{(q)}\;+\;X_2\otimes e_2^{(p)}\otimes e_2^{(q)},
\]
where $e_1,e_2$ are two new basis vectors at each of $p$ and $q$, $X_1=\W_{A\cup B}$,
and $X_2$ is obtained from $\W_{A\cup B}$ by an invertible diagonal map at each
site of $B\setminus A$ and a global sign.
\end{proposition}

\begin{proof}
Writing $\W_A$ with the variable $\sigma$ and $\W_B$ with $\tau$, the tensor
$\W_A\otimes\W_B$ is the form
\begin{equation}\label{eq:source}
 \int_{\sigma\tau}\ \prod_{x\in A\setminus B}a_x(\sigma)\ \prod_{y\in B\setminus A}b_y(\tau)\
 \prod_{c\in A\cap B}G_c ,\qquad G_c\in\cB ,
\end{equation}
the local space at a common site being $\cA\otimes\cA=\cB$.
Restrict every common site $c\ne p,q$ to $G_c=g_c(\sigma)\in\cA\subset\cB$.
At $p$ use the basis $\{1,\sigma\mid\varepsilon,\sigma\varepsilon\}$ of $\cB$ and at
$q$ the basis $\{\delta,\sigma\delta\mid 1,\sigma\}$; both are unimodular over
$\mathbb Z$, hence bases in every characteristic. Write
$G_p=f(\sigma)\,u_\lambda$ with $(u_1,u_2)=(1,\varepsilon)$ and
$G_q=v(\sigma)\,w_\mu$ with $(w_1,w_2)=(\delta,1)$, where $f,v\in\cA$ and
$\lambda,\mu\in\{1,2\}$ are the block indices. Let
$P=\prod a_x\prod g_c\,f\,v\in\cA$ and $Q=\prod_yb_y(\tau)$.

For $(\lambda,\mu)=(1,1)$ the form \eqref{eq:source} is
$\int_{\sigma\tau}P(\sigma)Q(\tau)\delta$. Since $\delta\tau=\delta\sigma$, we have
$\delta\,Q(\tau)=\delta\,Q(\sigma)$, and
$\int_{\sigma\tau}R(\sigma)\,\delta=\int_\sigma R$ for $R\in\cA$. Hence the block is
$\int_\sigma P(\sigma)\prod_yb_y(\sigma)=\W_{A\cup B}$ by \eqref{eq:frob}.

For $(2,2)$ the form is $\int_{\sigma\tau}PQ\,\varepsilon$. Now
$\varepsilon\tau=-\varepsilon\sigma$, so $\varepsilon\,Q(\tau)=\varepsilon\prod_yb_y(-\sigma)$,
and $\int_{\sigma\tau}R(\sigma)\varepsilon=-\int_\sigma R$. The block is
$-\W_{A\cup B}$ precomposed with $b_y(\sigma)\mapsto b_y(-\sigma)$ at each
$y\in B\setminus A$.

For $(2,1)$ the integrand contains $\varepsilon\delta=0$. For $(1,2)$ the form is
some tensor $N$. Scale $e_2^{(p)}$ by $t^{-1}$ and $e_2^{(q)}$ by $t$: the
blocks $(1,1)$ and $(2,2)$ are unchanged and $N$ is multiplied by $t$. Letting
$t\to0$ gives $Y$.
\end{proof}

The next inequality is the shared-leg separation (entropy) inequality for
block sums separated on two legs: see \cite[Corollary 3.5]{Zhou}, stated there
for every spectral point and any number of blocks, in every characteristic,
as an extension of the single-shared-leg case of the OpenAI preprint on the
matrix multiplication exponent cited there. We state the case of two blocks in
the language of prices and, to keep the note self-contained relative to
\cite{OAI}, derive it from the copying inequality (I2).

\begin{lemma}[Shared-leg separation, two blocks]\label{lem:blocks}
Let $p\ne q$ be two sites of a spectral space and let
$Y=X_1\otimes e_1^{(p)}e_1^{(q)}+X_2\otimes e_2^{(p)}e_2^{(q)}$, where $X_1,X_2$ are
nonzero tensors on a finite set of sites containing $p,q$. Then
\[
 H(Y)\ \ge\ d\,\log_2\!\bigl(2^{H(X_1)/d}+2^{H(X_2)/d}\bigr),\qquad d=d(p,q),
\]
with the convention $H(Y)\ge\max(H(X_1),H(X_2))$ if $d=0$.
\end{lemma}

\begin{proof}
Let $S$ be the set of sites. In $Y^{\otimes n}$ the sites $p$ and $q$ carry the same
word $\lambda\in\{1,2\}^n$. Projecting at $p$ and $q$ onto the words with exactly
$m$ letters $2$ is a restriction and gives
\[
 \Xi=\sum_{\lambda}\ e_\lambda^{(p)}\otimes e_\lambda^{(q)}\otimes\bigotimes_{i=1}^nX_{\lambda_i},
\]
a tensor carrying a common label with $N=\binom nm$ values on $I=\{p,q\}$. Append
copies of this label at the other sites of $S$, one at a time. By (I2) the price
increases in total by at most $(\delta(S)-\delta(I))\log_2N$, and $\delta(I)=d$.
In the resulting tensor every site knows $\lambda$; a local invertible map
depending on the label reorders the $n$ positions, and the tensor becomes
$\Delta_S(N)\otimes X_1^{\otimes(n-m)}\otimes X_2^{\otimes m}$, of price
$\delta(S)\log_2N+(n-m)H(X_1)+mH(X_2)$. Therefore
\[
 n\,H(Y)\ \ge\ H(\Xi)\ \ge\ d\log_2\tbinom nm+(n-m)H(X_1)+mH(X_2).
\]
Divide by $n$, let $n\to\infty$ with $m/n\to\rho$, and maximize
$d\,h(\rho)+(1-\rho)H(X_1)+\rho H(X_2)$ over $\rho\in[0,1]$, where $h$ is the binary
entropy; the maximum is the stated value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A spectral point on $J$ makes $J$, after identification of parties at distance
zero, a spectral space \cite[Section 2]{OAI}, so it suffices to prove the price
inequality. By Proposition~\ref{prop:blocks} and (I1),
$\omega(A)+\omega(B)=H(\W_A\otimes\W_B)\ge H(Y)$. The blocks $X_1,X_2$ are images
of $\W_{A\cup B}$ under invertible local maps, so $H(X_1)=H(X_2)=\omega(A\cup B)$,
and Lemma~\ref{lem:blocks} gives $H(Y)\ge\omega(A\cup B)+d(p,q)$.
\end{proof}

\section{Flats over every field: planar sets and a bound in space}

In this section the field is arbitrary and we work on a flat.

\begin{lemma}\label{lem:basic}
For finite sets $X$ of sites of the flat:
\begin{enumerate}
\item $\omega(X)\le\mw(X)$;
\item $\omega(X)\ge\operatorname{diam}X$;
\item $\omega(X\cup\{y\})=\omega(X)$ for every $y\in\conv X$;
\item for $p\ne q$ in $X$ and any site $z$,\quad
 $\omega(X\cup\{z\})\le\omega(X)+\omega(\{p,q,z\})-|p-q|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $\W_X$ is the limit of
$t^{-1}\bigl(\bigotimes_x(e_0+te_1)-\bigotimes_xe_0\bigr)$, a degeneration of
$\Delta_X(2)$; use (I1) and $\delta=\mw$. (2) Contracting every site other than
$a,b$ with $e_0^*$ restricts $\W_X$ to $\W_{\{a,b\}}$, a wire of price $|a-b|$.
(3) Place an additional leg of $\W_{X\cup\{y\}}$ at a point $y$. If $y=x\in X$, the
two legs at $x$ span $e_0e_0,e_0e_1,e_1e_0$, and the maps
$e_0e_0\mapsto e_0$, $e_0e_1,e_1e_0\mapsto e_1$ and
$e_0\mapsto e_0e_0$, $e_1\mapsto e_0e_1+e_1e_0$ show that the price is $\omega(X)$.
The price is convex in $y$, hence at most $\omega(X)$ on $\conv X$; contracting the
new leg with $e_0^*$ gives the reverse inequality. This is the argument used for
$\delta$ in \cite[Lemma 2.1]{Tomar}. (4) is
Theorem~\ref{thm:main} with $A=X$, $B=\{p,q,z\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:triangle}]
Let the triangle $T$ have vertices $0,w,u$, and put $a_j=ju$, $b_j=ju+w$. The
triangles $(a_j,b_j,a_{j+1})$ are translates of $T$ and the triangles
$(b_j,a_{j+1},b_{j+1})$ are translates of $-T$; let $\omega_+,\omega_-$ be the two
prices, which do not depend on $j$ by translation invariance. Starting from
$X_0=\{a_0,b_0\}$, with $\omega(X_0)=|w|$, append $a_1,b_1,a_2,b_2,\dots$ in this
order. By Lemma~\ref{lem:basic}(4), appending $a_{j+1}$ with $\{p,q\}=\{a_j,b_j\}$
costs at most $\omega_+-|w|$, and appending $b_{j+1}$ with
$\{p,q\}=\{b_j,a_{j+1}\}$ costs at most $\omega_--|u-w|$. After $2m$ steps, by
Lemma~\ref{lem:basic}(2),
\[
 m|u|\ \le\ \omega(X_{2m})\ \le\ |w|+m\bigl(\omega_++\omega_--|w|-|u-w|\bigr).
\]
Letting $m\to\infty$ gives $\omega_++\omega_-\ge|u|+|w|+|u-w|$. By
Lemma~\ref{lem:basic}(1) each of $\omega_\pm$ is at most half this perimeter, so
both are equal to half the perimeter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planar}]
By Lemma~\ref{lem:basic}(3) we may assume that $X$ is the vertex set of a convex
polygon with $m$ vertices, and by Lemma~\ref{lem:basic}(1) it suffices to prove
$\omega(X)\ge\mw(X)$. For $m=2$ the tensor is a wire and for $m=3$ this is
Theorem~\ref{thm:triangle}. Let $m\ge4$ and assume the statement
for all polygons with fewer vertices. The sum over
the $m$ edges of the two interior angles at their endpoints is $2(m-2)\pi\ge m\pi$.

Suppose first that some edge $pq$ has angle sum greater than $\pi$. The lines
carrying the two edges adjacent to $pq$ then meet at a point $z$ beyond $pq$, and
$\conv(X\cup\{z\})$ is $\conv X$ together with the triangle $pqz$; its vertices
are among $z$ and the vertices of $X$ other than $p,q$, so there are at most
$m-1$ of them.
By Lemma~\ref{lem:basic}(4) and Theorem~\ref{thm:triangle},
\[
 \omega(X\cup\{z\})\ \le\ \omega(X)+\tfrac12\bigl(|p-z|+|q-z|-|p-q|\bigr),
\]
while $\mw(X\cup\{z\})=\mw(X)+\tfrac12(|p-z|+|q-z|-|p-q|)$. By
Lemma~\ref{lem:basic}(3) and the induction hypothesis,
$\omega(X\cup\{z\})=\mw(X\cup\{z\})$, whence $\omega(X)\ge\mw(X)$.

Otherwise all angle sums equal $\pi$, which forces $m=4$ and $X$ a parallelogram.
Moving one vertex slightly gives quadrilaterals to which the previous case
applies; prices are Lipschitz in the positions of the sites \cite[(2.2)]{OAI} and $\mw$ is
continuous, so the equality passes to the limit.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:far}]
By Lemma~\ref{lem:basic}(3) we may assume $a,b,p,q\in X$. By
Lemma~\ref{lem:basic}(4) and Theorem~\ref{thm:triangle},
$\omega(X\cup\{z\})\le\omega(X)+\frac12(|z-p|+|z-q|-|p-q|)$. Contracting the other
sites with $e_0^*$ and using Theorem~\ref{thm:triangle} again,
$\omega(X\cup\{z\})\ge\omega(\{a,b,z\})=\frac12(|z-a|+|z-b|+|a-b|)$.

For the regular tetrahedron of edge $1$, let $ab$ and $pq$ be two opposite edges;
their midpoints are at distance $1/\sqrt2$. Let $z$ lie on the line through the
two midpoints, on the side of $pq$, at distance $L$ from the midpoint of $pq$.
Then $|z-p|=|z-q|=\sqrt{L^2+\frac14}$ and
$|z-a|=|z-b|=\sqrt{(L+\frac1{\sqrt2})^2+\frac14}$, so the right-hand side of the
inequality is $\sqrt{(L+\frac1{\sqrt2})^2+\frac14}-\sqrt{L^2+\frac14}+1$, which
tends to $1+\frac1{\sqrt2}$ as $L\to\infty$. The upper bound is
Lemma~\ref{lem:basic}(1); for a polytope in $\mathbb R^3$ with edge lengths
$\ell_e$ and interior dihedral angles $\vartheta_e$ one has
$\mw=\frac1{2\pi}\sum_e\ell_e(\pi-\vartheta_e)$, and here $\ell_e=1$,
$\vartheta_e=\arccos\frac13$. In characteristic $2$, for the prices of (I4), equality is (I4).
\end{proof}

\section{Verification script}\label{sec:script}
The following program (also provided as an ancillary file) checks the
identities of Proposition~\ref{prop:blocks} in exact integer arithmetic, for up to
two sites in $A\setminus B$, three in $B\setminus A$ and two further common sites
($8\,232$ coefficients). It shows how to \emph{check} the decomposition; the proof
above does not depend on it.
{\footnotesize
\begin{verbatim}
# Exact integer verification of the two-block decomposition (Proposition 7).
# Algebra B = Z[s,t]/(s*s, t*t); an element is a 2x2 integer array,
# x[i,j] = coefficient of (s to the i)(t to the j).  The source form is the
# coefficient of s*t in
#   prod a_i(s) * prod b_j(t) * prod over common sites of G_c.
import itertools

def mul(x, y):
    z = [[0, 0], [0, 0]]
    for i, j, k, l in itertools.product(range(2), repeat=4):
        if i + k < 2 and j + l < 2:
            z[i + k][j + l] += x[i][j] * y[k][l]
    return z

def add(x, y, c):
    return [[x[i][j] + c * y[i][j] for j in range(2)] for i in range(2)]

ONE = [[1, 0], [0, 0]]
S = [[0, 0], [1, 0]]
T = [[0, 1], [0, 0]]
D = add(S, T, 1)                           # delta = s + t
E = add(S, T, -1)                          # epsilon = s - t
integ = lambda x: x[1][1]

Fp = {1: [ONE, S], 2: [E, mul(S, E)]}      # site p: block 1 | block 2
Vq = {1: [D, mul(S, D)], 2: [ONE, S]}      # site q: block 1 | block 2

assert mul(E, D) == [[0, 0], [0, 0]]       # epsilon * delta = 0

total = 0
for nA, nB, nC in itertools.product(range(0, 3), range(1, 4), range(0, 3)):
    # nA sites in A minus B (1 or s), nB sites in B minus A (1 or t),
    # nC further common sites restricted to 1 or s.
    for a in itertools.product(range(2), repeat=nA):
        for b in itertools.product(range(2), repeat=nB):
            for c in itertools.product(range(2), repeat=nC):
                base = ONE
                for ai in a:
                    base = mul(base, S if ai else ONE)
                for bi in b:
                    base = mul(base, T if bi else ONE)
                for ci in c:
                    base = mul(base, S if ci else ONE)
                for f, v in itertools.product(range(2), repeat=2):
                    weight = sum(a) + sum(b) + sum(c) + f + v
                    w = 1 if weight == 1 else 0      # W on A u B
                    def val(lp, lq):
                        return integ(mul(base, mul(Fp[lp][f], Vq[lq][v])))
                    assert val(1, 1) == w            # block 1
                    # block 2: sign -1 on the state 1 of each
                    # site of B minus A, and a global sign -1
                    assert val(2, 2) == -((-1) ** sum(b)) * w
                    assert val(2, 1) == 0            # cross term
                    total += 3
print("two-block decomposition verified on", total,
      "coefficients (exact integer arithmetic)", flush=True)
try:
    input("Appuyez sur Entree...")
except EOFError:
    pass
\end{verbatim}
}

\paragraph{Statement on the work.} The author directed Claude (Anthropic), which
carried out the mathematical work and the writing under his direction. Nothing
here has been checked by a third party.

\end{document}